\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[letterpaper,top=1.04in,bottom=1.04in,left=1.15in,right=1.15in,headheight=15pt]{geometry}
\definecolor{ink}{RGB}{27,54,74}
\definecolor{sea}{RGB}{0,94,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={The rational Hodge conjecture for Fermat fourfolds of every degree},
pdfauthor={Sayed Barez}]{hyperref}
\makeatletter
\def\ps@paper{%
\def\@oddhead{\raisebox{-4pt}[0pt][0pt]{\vbox{\hbox to\textwidth{\small\sffamily\color{ink}Sayed Barez\hfil Rational Hodge classes on Fermat fourfolds}\vskip4pt{\color{ink}\hrule height .35pt}}}}%
\let\@evenhead\@oddhead
\def\@oddfoot{\hfil\small\sffamily\color{ink}\thepage\hfil}%
\let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\ph}{\varphi}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\rs}[1]{\href{https://rstation.ai/problems/hodge_conjecture/papers/#1}{rStation #1}}
\newcommand{\zen}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\numberwithin{equation}{section}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The rational Hodge conjecture for\\[4pt]
Fermat fourfolds of every degree\par}
\vspace{12pt}
{\large Sayed Barez\par}
\vspace{4pt}
December 15, 2026
\end{center}
\begin{abstract}
We prove the rational Hodge conjecture for smooth complex Fermat fourfolds
of every degree and for smooth projective fourfolds dominated by them.
We show that every balanced word of length six reduces, by integral
distribution relations and inverse pairs, to surface characters and
classes at ten explicit levels. A family of bounded linear functionals
on ordinary distributions controls the contribution of each large prime.
At levels divisible by 420, six parity tests and a single odd Dirichlet
character exclude the remaining four-factor class, uniformly in the
prime exponents. Seven of the ten levels admit surface representatives.
For the other three we use uniruled quotients at degrees 70, 110 and 114.
\end{abstract}

\section{Introduction}
Let $X_d^n$ be the smooth hypersurface $\sum_{i=0}^{n+1}x_i^d=0$ in
$\PP^{n+1}_{\C}$, where $d\ge 2$. Dimension four is the first case
of the Hodge conjecture beyond the Lefschetz theorems.

\begin{main}\label{th:main}
For every $d\ge 2$, the cycle class map
\[
 \mathrm{CH}^2(X_d^4)\otimes\Q\longrightarrow
 H^4(X_d^4,\Q)\cap H^{2,2}(X_d^4)
\]
is surjective. The rational Hodge conjecture holds in all codimensions
on every smooth projective complex fourfold dominated by $X_d^4$.
\end{main}

In particular, the result applies to smooth projective models of the
weighted Delsarte fourfolds in Corollary~\ref{cor:delsarte}.
The uniformity in $d$ comes from an integer calculation with just six
entries. Put $C_d=\frac1d\Z/\Z$ and let $B(x)=\{x\}-1/2$ off $0$,
with $B(0)=0$. A word is a list of nonzero members of $C_d$.
It is \emph{balanced} if
\begin{equation}\label{eq:balance}
 \sum_i B(t x_i)=0\qquad(t\in G_d=(\Z/d)^\times).
\end{equation}
We use signed words as well, extending this test linearly. The
\emph{level} of a word is a common denominator, and its \emph{order}
is the least one. Balance is unchanged on passing to any larger
multiple, since units reduce surjectively. In the free abelian group
on nonzero symbols $[x]$ we use the relations
\begin{equation}\label{eq:rel}
 [x]+[-x]=0,\qquad [1/2]=0,\qquad
 [z]=\sum_{q y=z}[y]\quad(q\ \text{prime},\ z\ne0,\ q\ord(z)\mid d).
\end{equation}
The half is used only when available. All the relations preserve
balance by oddness and the distribution identity for $B$.

\begin{main}\label{th:arith}
Modulo \eqref{eq:rel}, every balanced word of length at most six is an
integral sum of balanced words of length at most four and balanced
words at those levels in the following list that divide its order
\begin{equation}\label{eq:list}
 12,\ 15,\ 20,\ 21,\ 28,\ 33,\ 35,\ 39,\ 55,\ 57.
\end{equation}
At each listed level a single word suffices. Representatives are
given in Table~\ref{tab:words} and \eqref{eq:collapse}.
\end{main}

The proof first separates the terms whose orders involve a prime
$p$ from the rest. The difference of the first part and its negative
under $x\mapsto -x$ must repeat on all unit labels at $p$.
We measure the cost of that repetition on the last nonzero part of
an integral filtration. The test takes integer values there, yet
extends to higher orders with total absolute weight at most two.
This controls primes and exponents simultaneously. In particular, for
$p\ge 11$ only the levels $33,39,55,57$ are needed. The other
primes give pairs of labels from $4,3,5,7$ and a possible extra class
at $420$. Six entries could meet all six required parity conditions
only by meeting each one exactly once. A Fourier coefficient at
conductor $60$ excludes this configuration even at higher prime powers.

\paragraph{Relation to earlier work.}
Shioda's character description and the operations of Shioda, Ran
and Aoki \cite{Shioda,Ran,Aoki} turn the geometric question into a
problem on words. We use the formulation of Miranda, Movasati,
Rufino and Villaflor \cite{MMRV}. Kang \cite[Corollary 3.2]{Kang}
stated the fourfold result in a stronger form. For the issue with the
argument on products see Bhattacharjee \cite[Remark 3.21]{Bha} and
Li \cite{Li}. Our proof is independent of that result. For the
odd-degree case see \cite{Bha,Li}, and for finite ranges see
\cite{Jum,R184}. We use the ordinary distribution of Kubert
\cite{Kubert}. Peterson and Saller \cite{Pet,Saller} treat parity
and length at level $420$. Saller also finds the same ten pair
levels for length at most six when testing a pair level $q$
and lifts to $2q$ or to $rq$ for a prime $r\nmid q$. Here we
handle arbitrary simultaneous inflations and their lower layers.
The three geometric examples beyond surfaces come from
\cite{R167,R182,R180,R117,R184}. We give their constructions in
Section~\ref{sec:geometry} and check exactly which classes they supply.

\section{From characters to algebraic cycles}\label{sec:cycles}
In even length $h$, taking $t=1$ in \eqref{eq:balance} shows that
$\sum x_i=0$ in $C_d$. The diagonal group
$\mu_d^h/\mu_d$ acts on $X_d^{h-2}$. Its complex primitive middle
cohomology has one line for each ordered word $x_i=r_i/d$ with
$0<r_i<d$ and $\sum x_i=0$. Indeed in the residue description the
Jacobian monomial has exponents $r_i-1$, the pole order is
$\sum r_i/d$ and the second Hodge index is one less. For $h=2$
use the nontrivial characters in the reduced cohomology of $d$ points.
See \cite{Shioda} and \cite[Sections 2--3]{MMRV}.

Galois action on the coefficients of the character projectors
multiplies the word by units. Thus the rational primitive Hodge
subspace is the direct sum of the rational orbit spaces satisfying
\eqref{eq:balance}. The algebraic span is stable under the diagonal
group. We call a character \emph{algebraic} if its line lies in the
complexification of that span. Containment of all lines of an orbit
implies containment of its rational space by scalar extension.

\begin{lemma}\label{lem:cycles}
Suppose a balanced word of even length is an integral combination
of algebraic words modulo \eqref{eq:rel}, possibly after passing to
a common multiple of the levels. Then it is algebraic. A balanced
word of odd length is interpreted by appending a half.
\end{lemma}
\begin{proof}
An odd balanced word necessarily has even order by
\eqref{eq:balance} at $1$. The appended half makes its length even
and the sum of its entries integral.

Coordinate power maps pull a character up to a multiple of its
degree, and trace divided by the degree of the map reverses this
operation. Concatenation is the geometric join. An algebraic
factor can be deleted from an algebraic join by contracting with
the opposite character, algebraic by conjugation, using the
nondegenerate pairing between the two lines. These are the lift,
join and deletion operations of \cite[Propositions 3.2, 3.4, 3.5
and 3.8]{MMRV}. We recall the correspondence below for use with
tensors of curve characters.

Inverse pairs are algebraic in dimension zero. For the distribution
at $z=i/k$ in lowest terms, $qk$ divides the degree. If $k\ge 3$,
choose a lift of $i$ prime to $q$, possible also for $q\mid k$
since then $q\nmid i$. At degree $qk$ the roots have numerators
$i+jk$ for $0\le j<q$. Append $-z$ and, for $q=2$, a half.
For $q\ge5$ this is Aoki's standard character
\cite[Theorem 2-1]{Aoki}, \cite[Definition 3.7 and Proposition 3.7]{MMRV}.
For $q=2,3$ the balanced quadruple is algebraic by Lefschetz $(1,1)$.
For $k=2$ the roots are inverse pairs and possibly a half. Replacing
the appended $-z$ by subtraction of $[z]$ costs one inverse pair.

Thus in a signed identity every relation is a combination of genuine
algebraic blocks and halves. After completing odd words, the net
number of halves is even by parity of lengths. Pair them and move
all negative blocks to the opposite side. This gives an equality of
multisets with the target plus known blocks on one side and known
blocks on the other. Add a common pair if needed. For an identity $A*B=C$ of
concatenations with $B,C$ algebraic, join $C$ to the opposite
of $B$. Permuting coordinates leaves $A$ followed by inverse
pairs, which can be deleted by \cite[Theorem 1-4(ii)]{Aoki}.
Here $A$ is the target, and all the completed words have even
length. This gives the required cancellation.
\end{proof}

\paragraph{Join on tensor lines.}
For a common degree $m$ and dimensions $a,b$, blow up
$X_m^{a+1}\times X_m^{b+1}$ along $X_m^a\times X_m^b$, using the
last coordinate hyperplane in either factor. Write $j:E\hookrightarrow
\widetilde X$ and $\pi:E\to X_m^a\times X_m^b$ for the exceptional
divisor and projection. The Shioda--Katsura morphism
$f:\widetilde X\to X_m^{a+b+2}$ has degree $m$
\cite[Lemma 1.4 and Theorem 1.7]{SK}. On the tensor of two primitive
lines the join and its inverse on the image are
\[
 f_*j_*\pi^*,\qquad -m^{-1}\pi_*j^*f^*
\]
with primitive projection understood. Indeed the quotient by the
diagonal $\mu_m$ fixes $E$ pointwise, and the subsequent blowdown
adds only summands on which one whole coordinate block acts trivially.
They have none of the characters in question, since every entry is
nonzero. Thus $f^*f_*$ acts by $m$ on the indicated classes, while
$\pi_*j^*j_*\pi^*$ acts by $-1$ by the exceptional normal bundle.
Equivariance gives the concatenated character. See also
\cite[Theorem II]{Shioda} and \cite[Lemma 2.3 and Proposition 2.4]{Li}.
All correspondences here are algebraic, including the primitive
projections obtained by removing hyperplane powers. For $2j$ curve
characters the iterated join gives a line on $X_m^{6j-2}$ with a Tate
shift by $2j-1$ steps. Each triple must have sum zero, but no partial
tensor has to be of Hodge type $(r,r)$.

\section{Integral distributions and bounded tests}\label{sec:tests}

For $d\ge1$ let $U_d$ be generated over $\Z$ by $[x]$ for $x\in C_d$
subject only to the distributions in \eqref{eq:rel}, now including
$z=0$ with $[0]$ cancelled on both sides. Thus $[0]$ splits off
freely and $[1/2]=0$ when $2\mid d$. Write $c[x]=[-x]$ and
$\sigma_s[x]=[sx]$ for a unit $s$. We will need an auxiliary module
in which one prime power has already been separated.

\subsection{A basis and its dual}
Let $P$ be a prime power or $1$, $(P,m)=1$, and set $T=G_P$, a
singleton if $P=1$. Let $W(P,m)$ have generators $(u;y)$ for
$u\in T$, $y\in C_m$, and relations
\begin{equation}\label{eq:W}
 (u;y)=\sum_{q z=y}(q^{-1}u;z)
 \qquad(q\ \text{prime},\ q\ord(y)\mid m).
\end{equation}
In particular $W(1,m)=U_m$. Negation $c$ acts on both coordinates.
Write $y=b/e$ in lowest terms, with $e=1$ for zero. Set
\[
 V_e=\bigotimes_{q^\nu\parallel e}
 \frac{\Z[G_{q^\nu}]}{\langle\text{fiber sums for }
             G_{q^\nu}\longrightarrow G_{q^{\nu-1}}\rangle},
 \qquad V_1=\Z .
\]
Here a fiber sum is the sum of the basis symbols over a fiber.
Write $\delta_b$ for the image of a unit label in this tensor
quotient under the Chinese remainder isomorphism. Omitting one
point per local fiber gives a basis in each factor. The corresponding
coordinate functions are differences of indicators of a retained
and an omitted point in the same fiber. Their products give the
coordinates on $V_e$. An exact factor $2$ gives $V_e=0$.

\begin{lemma}\label{lem:dual}
Filter $W(P,m)$ by increasing order $e$ of the second coordinate.
The layer at $e$ is $\Z[T]\otimes V_e$, and the retained symbols
over all layers form an integral basis. For $f\mid m$ the projection
on the layer at $f$ extends to a rational map $F_f$ on $W(P,m)$.
With the quotient $\ell^1$ norm on $V_f\otimes\mathbb R$ and the
sum norm over $T$, it satisfies
\begin{equation}\label{eq:cost}
 \norm{F_f(u;b/e)}
 \le \frac{\ph(f)}{\ph(e)}2^{\omega(e)-\omega(f)}
 \le 2\quad(f\mid e),
 \qquad F_f(u;b/e)=0\quad(f\nmid e),
\end{equation}
where $\omega$ counts distinct primes. The bound is at most one
unless $f$ is odd and $2\parallel e$.
\end{lemma}
\begin{proof}
In \eqref{eq:W} the new terms of exact order $qe$ run over a
reduction fiber. If $q\nmid e$ there is also one term of order
$e$. Consequently the leading relations are precisely the local
fiber sums for each first label. Successive elimination gives
spanning by the retained symbols, introducing lower orders only
at proper divisors.

For $f\mid e$ define
\begin{equation}\label{eq:F}
 F_f(u;b/e)=\frac{\ph(f)}{\ph(e)}
 \prod_{\substack{q\mid e\\q\nmid f}}(1-R_q)
             \bigl(\delta_{u e/f}\otimes\delta_{b\bmod f}\bigr).
\end{equation}
In this formula $R_q$ multiplies both labels by $q^{-1}$ in
their respective unit groups, and $u e/f$ denotes multiplication
of $u$ by the integer $e/f$. The operators commute. For $f\nmid e$
use zero.

To verify \eqref{eq:W} when $f\mid e$, all $\ph(qe)/\ph(e)$
new terms have unchanged first label in \eqref{eq:F} and the same
numerator modulo $f$. For $q\mid e$ they exhaust the sum.
Otherwise the factor $1-R_q$ compensates for the old term
$(q^{-1}u;q^{-1}b/e)$, the latter inverse taken modulo $e$.
If $f\nmid e$ but $f\mid qe$, the new labels at $f$ fill a
last $q$-fiber uniformly. Its sum vanishes even after any of the
unit permutations. In the remaining case all images vanish.

At $e=f$ this is the basis quotient on each first label, and all
smaller orders have zero image. Applying it to a largest order in
a putative dependence proves independence. The norm estimate follows
by expanding the product. Each new prime power $q^\nu$ costs
$2/(q^{\nu-1}(q-1))$, and raising an existing exponent only decreases
the bound.
\end{proof}

The maps in \eqref{eq:F} commute with negation and the separate
unit actions. A nonzero integral vector in $V_f$ has norm at least
one, since some product of coordinate differences is nonzero and
each such functional has dual norm at most one.

\pagebreak[4]
\begin{lemma}\label{lem:even}
A signed word is balanced if and only if its image in $U_d$ is
fixed by $c$.
\end{lemma}
\begin{proof}
Over $\Q$ the unit representation on $U_d$ is regular. Indeed
over $\C$ the layer $V_e$ retains just the characters of conductor
$e$, each once, by the fiber sums. The map
$[x]\mapsto(B(tx))_{t\in G_d}$ is well defined by distribution
and kills the even part. For a primitive odd character $\chi$ of
conductor $e$, its Fourier test on $[1/e]$ is a nonzero multiple
of $\sum_{b\in G_e} b\chi(b)$ with least positive representatives.
This sum is nonzero by the functional equation of the primitive
Dirichlet $L$-function and $L(1,\overline\chi)\ne 0$
(equivalently $L(0,\chi)=-e^{-1}\sum b\chi(b)\ne0$).
Thus the kernel is exactly the even part over $\Q$. The integral
claim follows from freeness.
\end{proof}

For an involution on an abelian group $V$ write
\[
 H^+(V)=\ker(1-c)/(1+c)V,\qquad
 H^-(V)=\ker(1+c)/(1-c)V .
\]
By Lemma~\ref{lem:even}, balanced words modulo \eqref{eq:rel}
are measured by $H^+(U_d)$ with the summand of $[0]$ omitted.
Indeed the distributions at zero just say that the nonzero $q$th
roots of zero sum to zero, a consequence of inverse pairs and the
half. Norms $(1+c)v$ are sums of inverse pairs.

\subsection{Separating one prime}
Take $d=P m$, $P=p^a>2$ the exact power of $p$ in $d$. Write
$W=W(P,m)$ and let $N:U_m\to W$ send $[y]$ to $\sum_{t\in T}(t;y)$.
This is well defined by \eqref{eq:W}, and the basis in
Lemma~\ref{lem:dual} proves it is injective with image exactly
the vectors constant in the first label. We have an exact sequence
\begin{equation}\label{eq:sequence}
 0\longrightarrow U_m
 \xrightarrow{\,Y\mapsto (NY,(\sigma_p^{a-1}-\sigma_p^a)Y)\,}
 W\oplus U_m\longrightarrow U_d\longrightarrow 0 ,
\end{equation}
where $(t;y)$ maps to $[t/P+y]$ and the second summand is included
on symbols. To see this, expand every entry of positive $p$-order
exponent $k$ by successive $p$-division as
\begin{equation}\label{eq:expand}
 [u/p^k+y]\longmapsto
 \sum_{\substack{t\in T\\t\equiv u\pmod {p^k}}}
            (t;p^{k-a}y),\quad p\nmid u,\quad y\in C_m .
\end{equation}
Negative powers of $p$ act by inverses on $C_m$. The other
distributions commute with this expansion, since they permute
the fibers by multiplication by units. The relations left at a
$p$-free $y$ are $[y]-[p^{-1}y]=N[p^{-a}y]$, precisely the first
map in \eqref{eq:sequence} after reindexing. This gives the
presentation in both directions.

The first labels in every layer of $W$ are exchanged in distinct
pairs $t,-t$. A fixed vector there is a norm, by taking its
component at one of each pair, and an anti-invariant is a difference
by the same construction. Lifting and subtracting down the filtration
gives
\begin{equation}\label{eq:acyclic}
 H^+(W)=H^-(W)=0 .
\end{equation}
Call a word \emph{reduced} if no nonempty sublist vanishes modulo
\eqref{eq:rel} at the order of the whole word. Delete any such sublist and repeat at the
new order. Each deletion preserves balance and holds at the
original level. Negative entries can always be replaced by the
opposite positive symbols modulo inverse pairs.

For a reduced balanced word, denote by $\gamma$ the expansion of
its $p$-active entries (those with $k>0$) and by $Z$ the remaining
word in $U_m$. Lemma~\ref{lem:even} and \eqref{eq:sequence} give
a unique $Y\in U_m$ such that
\begin{equation}\label{eq:boundary}
 (1-c)\gamma=NY,\qquad
 (1-c)Z=(\sigma_p^{a-1}-\sigma_p^a)Y .
\end{equation}
Then $cY=-Y$ by injectivity of $N$, and $Y\ne0$ by
\eqref{eq:acyclic} if $d$ is the actual order.

\begin{prop}\label{prop:cut}
Let $p^a$ exactly divide the order of a reduced balanced word,
and let $h_+$ be the number of its $p$-active entries. Then
$a(p-1)\le 4h_+$. If every entry has odd order, $a(p-1)\le 2h_+$.
\end{prop}
\begin{proof}
The case $p^a=2$ is immediate. For $1\le j\le a$ let
$\beta_j$ be $1-c$ applied to the expansion of the entries
with $k\ge j$. Each $\beta_j$ is nonzero by \eqref{eq:acyclic}
and reducedness. The first is constant on $T$ by
\eqref{eq:boundary}. On removing the terms with $k<j$,
\eqref{eq:expand} shows that $\beta_j$ is constant on fibers
modulo $p^{j-1}$ for $j\ge2$.

Take $f$ to be the highest nonzero basis level of $\beta_j$.
Then $F_f(\beta_j)$ is integral and nonzero, and one entire
fiber has norm at least one at each label. For an entry $x$
write $k_x$ for its exponent and put $w_x=2$ if its $m$-part
has order exactly divisible by $2$ to the first power, and
$w_x=1$ otherwise. By \eqref{eq:cost} and \eqref{eq:expand},
\[
 \begin{cases}
 (p-1)p^{a-1}& j=1,\\
 p^{a-j+1}&j\ge2
 \end{cases}
 \ \le\ \norm{F_f(\beta_j)}
 \ \le\ 2\sum_{k_x\ge j}w_x p^{a-k_x}.
\]
Divide by $p^{a-j+1}$, sum over $j$, and multiply by $p-1$.
The geometric series gives
\[
 (a-1/p)(p-1)\le
          2\sum_{k_x>0} w_x(1-p^{-k_x}).
\]
Since $a(p-1)$ is an integer and $(p-1)/p<1$, rounding gives
both assertions.
\end{proof}

\section{The primes at least eleven}\label{sec:large}
Let a nonempty reduced balanced word have length $h\le6$ and
order $d$. Suppose its largest prime factor $p$ is at least $11$.
We use \eqref{eq:boundary} to show that its class is a sum of
classes at $33,39,55,57$ and a word of length at most four.

\subsection{Possible layers of the difference}
Proposition~\ref{prop:cut} gives $p\le25$, $a\le2$, and $a=2$
only at $11,13$. If $a=2$, the highest nonzero row of $\beta_2$
in the proof of the proposition is nonzero on two opposite
fibers modulo $p$, by anti-invariance. They are distinct, so
$2p\le4h_2$ with $h_2$ the number of entries of exponent two.
This forces $p=11$ and $h_2=6$. Then $\beta_1=\beta_2$ and its
cost is at least $p(p-1)>4h_2$, a contradiction. Hence $a=1$ and
\begin{equation}\label{eq:Z}
 (1-c)Z=(1-\sigma_p)Y .
\end{equation}

Choose any $f$ maximal under divisibility among the nonzero basis
levels of $Y$, and let $v\in V_f$ be its component.
Unit actions introduce lower terms only at proper divisors, so
$cv=-v$. Likewise \eqref{eq:F} on $NY$ reads $v$ at every first
label, even when there are incomparable maximal levels. We obtain
\begin{equation}\label{eq:max}
 (p-1)\norm{v}\le 4h_+,\qquad
 (p-1)\norm{v}\le 2h_+\quad\text{if }2\mid f.
\end{equation}
In particular $\norm{v}\le 12/5$. Neither $1$ nor $12$ occurs:
at $12$ the two local factors are both odd of rank one, with
even tensor product. Also $2\parallel f$ would give a zero layer.

If $f$ has a prime-power factor other than $3,4$, there is a
product of local differences nonzero on $v$ with support disjoint
from its negative. Indeed, fix the tests on the other factors
from any nonzero coordinate. For a first power $q\ge5$, the graph
on $G_q$ with edges between distinct nonopposite points is connected,
so some such difference is nonzero. For a higher power other than
$4$, the opposite fibers are distinct. The test and its negative
translate read opposite nonzero integers with disjoint supports,
so $\norm{v}\ge2$. The even bound in \eqref{eq:max} now allows
only $f=4$ among even choices.

\begin{lemma}\label{lem:fiber}
An odd maximal $f$ has no factor $q^\nu\parallel f$ with
$q\ge7$ or $\nu\ge2$.
\end{lemma}
\begin{proof}
Separate this factor and let $E$ be the tensor quotient of the
other factors. Write $v$ as integral vectors $v_i$ in $E$, indexed
by $G_{q^\nu}$, up to a common translation on each reduction
fiber. Its norm equals
\[
 \sum_{\text{fibers }S}\ \inf_{z\in E\otimes\mathbb R}
                              \sum_{i\in S}\norm{v_i-z}.
\]
Indeed one first quotients the other factors and then the fiber
sums. Distinct integral values are at distance at least one.

If $\nu=1$, the sole fiber has $q-1\ge6$ points. Three disjoint
pairs of unequal values would cost at least three. Thus a value
occurs at least $q-3$ times. Otherwise a largest group of size
at least three could be matched to three outside it, or, if
all groups have size at most two, one could sort six points in
equal groups and pair the first three in order with the last
three. Subtract the unique majority value. Since $cv=-v$,
negation permutes the exceptions, so there are precisely two,
at opposite indices.

If $\nu\ge2$, opposite fibers are distinct and have equal cost.
Each nonconstant fiber costs at least one. Hence exactly two
fibers are nonconstant, and each costs at most $6/5$. In each
there is just one exception to a common value. Indeed three
distinct values cost at least $3/2$ by summing the three pairwise
distances, and two values repeated twice each cost at least two.
After subtracting the constants the exceptions are again opposite.

At each exceptional index take a coordinate test of dual norm
at most one reading at least one on the exception. At the other
indices of that fiber take minus the sum of its exceptional tests
divided by the number of ordinary indices. Use zero elsewhere.
The resulting functional $\lambda$ kills fiber sums, has dual
norm at most one, and reads at least two on $v$. At ordinary
indices its local norm is at most $1/2$ since there are either
two exceptions among at least six or one among at least three.

Apply $\lambda$ to \eqref{eq:F} at each first label. In the only
case of cost greater than one in \eqref{eq:cost}, the factor
$1-R_2$ occurs. The two local labels in each corresponding
pair differ by scaling by $2^{-1}$, so cannot both be exceptional:
$2\not\equiv\pm1\bmod q^\nu$. Their combined cost is at most
$3/2$ and the other normalized factors cost at most one.
Thus $2(p-1)\le 3h_+\le18$, which is impossible.
\end{proof}

The odd possibilities are now $3,5,15$. For $p\ge17$ only $3$
survives \eqref{eq:max}. At $p=13$ a maximal $5$ or $15$ would
saturate \eqref{eq:max}, forcing $Z=0$. Then $\sigma_{13}Y=Y$
by \eqref{eq:Z}. But $13$ generates $G_5$ and is $1$ modulo $3$,
so its invariant space vanishes after quotienting the $5$-factor
by constants.

For $p=11$ suppose $f=15$. The $V_3$ factor is odd of rank one,
so the $V_5$ coefficient must be even. It is an integer multiple
$k\ne0$ of $\delta_1+\delta_{-1}$ modulo constants. Indeed, the difference
of a representative and its reflection is constant of sum zero.
Thus $h_+\ge5$. Let $\lambda$ be the difference at $3$ times the
quadratic character at $5$. It reads $\pm 2k$ and is negated by
$\sigma_{11}$. Apply $\lambda F_{15}$ on $U_m$ to \eqref{eq:Z}.
The right side has absolute value at least four. The left side
comes from at most one inactive entry. If its order $e$ is even
and $15\mid e$, $1-R_2$ kills the response since $\lambda(2)=1$.
Otherwise the cost before $1-c$ is at most one, a contradiction.

Consequently $Y$ is a sum of anti-invariant components $Y_e$
at the levels in this table that divide $m$.
\[
 \begin{array}{c|ccccc}
 p&11&13&17&19&23\\ \hline
 e&3,4,5&3,4&3&3&3
 \end{array}
\]
Indeed all basis levels divide some maximal one, and these
submodules are independent off the freely split zero symbol.
At $3,4$ write $Y_e=K_e[1/e]$ using the relations at zero and
at the half. The individual tests give
\begin{equation}\label{eq:K}
 (p-1)|K_3|\le4h_+,\qquad (p-1)|K_4|\le2h_+ .
\end{equation}
At $23$ all six entries would have to be active, contradicting
\eqref{eq:Z} since $23$ negates $Y_3$.

\subsection{Two equality cases}
We now exclude the $4$ component and the prime $17$. For the
following calculations an active symbol has the form
$[u/p+b/e]$, with $e$ the exact order of its $p$-free part.
We may use positive symbols throughout. In $\Z[T]$ set
\[
 A_u=\delta_u-\delta_{-u},\qquad J_u=\delta_u+\delta_{-u}.
\]
Write $\sigma_s$ for multiplication by $s$ on labels here too.
When several symbols have a given $e$, a sum indexed by $e$
runs over them with multiplicity.

\begin{lemma}\label{lem:four}
$K_4=0$.
\end{lemma}
\begin{proof}
If $K_4\ne0$, then $|K_4|=1$. At $13$ all six terms must be
active. At $11$, $\sigma_{11}$ negates $Y_4$, so $Z\ne0$ by
\eqref{eq:Z} and exactly five are active. Every term saturates
the $4$ test. By the factors of \eqref{eq:cost} this allows
only $e=4,12$. Let $\lambda$ be the odd difference on $G_4$.
The contributions to $\lambda F_4((1-c)\gamma)$ are respectively
\begin{equation}\label{eq:four}
 \lambda(b)J_u,\qquad \tfrac12\lambda(b)(J_u+J_{3u}) .
\end{equation}
Thus each pair of labels modulo sign receives absolute weight
exactly one without cancellation.

The $f=1$ test of $NY$ vanishes, since the corresponding test on
$Y$ is even. By \eqref{eq:F} its equation after multiplication by
two is
\[
 (\sigma_4-\sigma_2)D=0,\qquad
 D=\sum_{e=4} A_u+\tfrac12\sum_{e=12}(A_{3u}-A_u).
\]
As $2^5=-1$ modulo $11$ and $2^6=-1$ modulo $13$, the odd vector
$D$ is zero. An $e=4$ entry would be alone at its label
pair, contradicting $D=0$. At $f=12$ the product of the two local differences
is even and the response on $NY$ is zero. Each $e=12$ entry
contributes $\pm A_u$. Hence each starting label modulo sign
occurs an even number of times, excluding five terms. With six
terms each occupied start occurs exactly twice by \eqref{eq:four}.
After halving, the edges $\{u,3u\}$ give a perfect matching on
the six sign pairs. Multiplication by $3$ modulo sign at $13$
has two cycles of length three, so this too is impossible.
\end{proof}

\pagebreak[4]
\begin{lemma}\label{lem:seventeen}
The prime $17$ does not occur.
\end{lemma}
\begin{proof}
Here $Y=\pm[1/3]$, by \eqref{eq:K}, and $h_+\le5$ by
\eqref{eq:Z} since $17\equiv-1\bmod3$. Use the odd difference
$\lambda$ at $3$. The response at $f=3$ fills eight pairs of
opposite labels with absolute weight one each. An $e=6$ term
contributes $\lambda(b)(J_u+J_{2u})$, of total weight two on
the pairs. Every other term has weight at most one, with equality
possible only at $e=3,12,30$ by \eqref{eq:cost}. Thus at least
three terms have $e=6$.

With four or more, at most one other term occurs. If it has
$e\notin\{1,2,3,6\}$, test at $f=e$, or at $e/2$ when
$2\parallel e$. No other entry reaches this layer, and the
response is nonzero. Choose a local difference product reading
one at $b$ and use that $u,-u,2u,-2u$ are distinct. This
contradicts the support of $Y$.

With exactly three, the other two weights must be one with
no cancellation. The $e=6$ terms occupy six pairs. An $e=30$
term would require four distinct pairs $u,2u,5u,10u$ by
\eqref{eq:F}. An $e=12$ term contributes half at each of
$2u,4u$, forcing a second such term with the same $u$ up to
sign, as $2$ has order four modulo sign. The $b$ residues agree
modulo $3$ by the common sign. At $f=4$, \eqref{eq:four} forces
opposite residues modulo $4$. At $f=12$ the opposite local signs
then force equality of the actual $u$'s, since the response is
the product of the local signs times $A_u$. The two symbols differ
by a half. Combining them by $2$-distribution replaces them by
one with $e=6$ and preserves \eqref{eq:boundary}.

We are left with at most five entries at $e=1,2,3,6$. Put
\[
 D=\sum_{e=3}A_u+\sum_{e=6}(A_{2u}-A_u),\qquad
 H=\sum_{e=1}A_u+\sum_{e=2}(A_{2u}-A_u).
\]
The $f=1$ equation from \eqref{eq:F} is
\begin{equation}\label{eq:17}
 (\sigma_3-1)D=-2H .
\end{equation}
The $f=3$ test modulo two makes every coordinate of $D$ odd.
At least four entries have $e=3,6$, so at most one contributes
to $H$. Sum \eqref{eq:17} over eight successive powers of $3$,
a half-system since $3$ has order sixteen modulo $17$. The left
side telescopes to twice an odd integer up to sign. Thus $H$
has odd sum there, excluding zero and $e=2$. One $e=1$ term
remains and the other four must all have $e=6$ to fill the eight
pairs. Therefore $D$ takes only the values $\pm1$, and its
positive set is an interval of eight consecutive powers of $3$
by \eqref{eq:17}. Each $A_{2u}-A_u$ pairs two positive positions
$-u,2u$ by multiplication by $-2=3^6$. An interval of eight
in $\Z/16$ contains only two edges at difference $\pm6$, too
few for a matching.
\end{proof}

\subsection{Realizing the difference at pair levels}
Only $(p,e)=(11,3),(11,5),(13,3),(19,3)$ remain. For each
component choose $\gamma_e\in W(p,e)$ with
$(1-c)\gamma_e=NY_e$, possible by \eqref{eq:acyclic}.
Put $Z_e=0$ when $p\equiv1\bmod e$, and $Z_e=Y_e$ when
$p\equiv-1\bmod e$. These exhaust the cases. The image of
$\gamma_e+Z_e$ in $U_{pe}$ is fixed by \eqref{eq:sequence},
hence balanced. The difference $\gamma-\sum_e\gamma_e$ in
$W(p,m)$ is fixed and therefore a norm by \eqref{eq:acyclic}.
It remains to treat the balanced word $Z-\sum_e Z_e$.

At $13,19$ no correction is needed and at most three inactive
terms remain by \eqref{eq:max}. At $11$ there are at least
three active terms and only $Z_3$ can contribute. The length
after correction is at most
\[
 6-h_+ +\lfloor4h_+/10\rfloor\le4
\]
by \eqref{eq:K}. This proves the asserted reduction for large
primes, including any part supported away from the selected prime.

\section{Small primes and arbitrary powers of 420}\label{sec:420}
We compute just the part of the ordinary distribution needed
to finish the arithmetic argument. Call $4$ and the odd primes
\emph{labels} in this section. A sign rectangle at a product of
distinct labels is a product, under the Chinese remainder theorem,
of a pair $\{a,-a\}$ of units at each label.

\begin{lemma}\label{lem:layers}
For $f>1$, $H^+(V_f)$ vanishes unless $f$ is a product of an
even number of distinct labels. In this latter case it has order
two, and counting the coefficients in any one sign rectangle
modulo two detects the nonzero class.
\end{lemma}
\begin{proof}
An exact factor $2$ gives a zero quotient. At an odd prime of
exponent at least two or at $2$ of exponent at least three the
opposite fibers are distinct. The summands on each pair of
fibers are exchanged freely, even after tensoring with the
other factors. Both $H^+$ and $H^-$ thus vanish.

For a label $\ell$ there is an exact sequence of free abelian
groups with involution
\[
 0\longrightarrow\Z\longrightarrow\Z[G_\ell]\longrightarrow
 V_\ell\longrightarrow0
\]
where $1$ maps to the full sum. Tensor with the other factors.
The middle group still consists of exchanged pairs, so the
two-periodic cohomology sequence for $1-c,1+c$ interchanges
$H^+$ and $H^-$ on passing from the left to the right group.
Starting with $H^+(\Z)=\Z/2$ and $H^-(\Z)=0$ proves the order
claim. A sum of one representative from each opposite pair
at one label is anti-invariant in the quotient. The tensor
product of such sums at an even number of labels is fixed.
Every rectangle has count one on it, whereas norms and local
fiber sums have even counts. This proves detection.
\end{proof}

For a fixed element of $U_d$, work down the filtration.
Whenever its leading component is a norm, lift the norm integrally
and subtract it. At a two-label level, it suffices by
Lemma~\ref{lem:layers} to exhibit a balanced representative with
odd primitive rectangle count. These representatives will be given
below. This applies in particular to all the levels $pe$ from
Section~\ref{sec:large}. For $d$ supported on $2,3,5,7$ the only
other possible nontrivial layer above $1$ is at $420$. Its
exclusion must be made on the original short word, since
subtracting norms can increase length.

\subsection{Six parity tests}
Suppose $420\mid d$, write $d=2^a m$ with $m$ supported on
$3,5,7$, and put $f=105$. There are six sign rectangles on
$G_f$. On each take $\lambda$ to be the product of the three
differences of indicators of the two points at each prime.
It is odd under negation. Define on $U_m$
\[
 L([b/e])=
 \begin{cases}
 \dfrac{\ph(105)}{\ph(e)}\lambda(b\bmod105)&105\mid e,\\
 0&105\nmid e.
 \end{cases}
\]
This is $\lambda F_{105}$, since there are no additional primes
when $105\mid e$. Its values lie in $\Z_{(2)}$, the rationals
with odd denominator, and $Lc=-L$.

In $W(2^a,m)$ take $\beta_2$ as in Proposition~\ref{prop:cut},
using the entries with $2$-exponent $k\ge2$. The word need only
be balanced. By \eqref{eq:boundary}, $\beta_1$ is constant in
its first label. The expansion of a term with $k=1$ already
uses every odd first label. Thus $\beta_2=NY'$ for an integral
$Y'\in U_m$. Average over first labels by sending
$(t;y)\mapsto[y]/\ph(2^a)$, compatible with \eqref{eq:W}.
For terms $x=u/2^k+b/e$ in lowest local form this gives
\begin{equation}\label{eq:parity}
 L(Y')=\sum_{\substack{k\ge2\\105\mid e}}
 2^{2-k}\frac{\ph(105)}{\ph(e)}\lambda(2^{k-a}b).
\end{equation}
Indeed each term supplies $2^{a-k}$ labels and the difference
under $c$ contributes a factor two. Signed coefficients are
understood. The whole expression is $2$-integral even when its
individual terms are not.

On balanced words the residue of \eqref{eq:parity} modulo two
respects \eqref{eq:rel}. Opposites cancel and the half contributes
nothing. Odd-prime distributions preserve it by the distribution
property of $L$ after multiplying the odd coordinate by $2^{k-a}$.
A $2$-division at $k\ge2$ preserves it by \eqref{eq:expand}.
At $k=1$ this division introduces twice an element of $\Z_{(2)}$,
and at $k=0$ it contributes nothing. Thus the tests survive
the subtraction of norms and all distribution manipulations.

Remove all layers above $420$ by norms as in
Lemma~\ref{lem:layers}. At this stage \eqref{eq:parity} sees
only entries of exact order $420$, and modulo two it is precisely
a rectangle count there. The odd numerator is multiplied by a
fixed unit, which permutes the rectangles. The label $4$ has
only one sign pair. Consequently a nonzero class in this layer
would make all six original tests odd.

Each original entry contributes to at most one rectangle.
Since there are at most six entries, there must be six, one
in each rectangle. Now the single summand in each test must
have $2$-adic valuation zero. As $\ph(e)/\ph(105)$ is odd,
this forces $k=2$. This reasoning uses no estimate of the
real size of a $2$-adic unit.

\subsection{One Fourier coefficient}
Write the entries as $r/(4e)$ in lowest terms, $105\mid e$.
Since $b\equiv r/4\bmod e$, the six rectangles are determined by
the $r$'s up to multiplication by one fixed unit. In particular
exactly three $r$'s are $\pm1$ modulo $5$, and the other three
are $\pm2$.

Let $\chi$ be the product of the nontrivial characters at $3,4$
and the quartic character at $5$ with $\chi_5(2)=i$. This is
primitive odd of conductor $60$, with $\chi(7)=-i$. Average
\eqref{eq:balance} over $G_d$ against $\chi$. For each entry
reduce to $G_{4e}$ and substitute $u=tr$. The resulting average
for that entry is
\[
 \frac{\chi(r)^{-1}}{\ph(4e)}(1-\chi(7))
              \sum_{u\in G_{60}}\chi(u) B(u/60).
\]
In fact, raising an existing prime exponent preserves the
unnormalized sum by distribution. On adjoining $7$ for the
first time the one nonunit branch has to be subtracted, giving
the displayed Euler factor. The primitive sum is nonzero by
Lemma~\ref{lem:even}'s Dirichlet calculation, or directly it
is $-2+2i$. We conclude
\[
 \sum_{\text{six entries}}\chi(r)^{-1}
                  \frac{\ph(420)}{\ph(4e)}=0 .
\]
The real part is a sum of three signed reciprocals of odd
integers, which is odd modulo two. This contradiction removes
the $420$ layer for all exponents.

\begin{proof}[Proof of Theorem~\ref{th:arith}]
Delete trivial sublists as in Section~\ref{sec:tests}. If the
largest prime is at least $11$, Section~\ref{sec:large} gives
the four possible pair levels and the short remainder.
Otherwise only the pairs from $4,3,5,7$ remain by the calculation
above. At each pair layer, subtracting the corresponding balanced
word of Table~\ref{tab:words} after the conversion below, if
needed, makes the leading component a norm. This is proved by
the parity calculation immediately following the table.
Lift the norm and continue downwards. No $[0]$ term occurs
since it splits off freely. This yields \eqref{eq:list}.
\end{proof}

\section{The ten pair classes}\label{sec:ten}
For each level $q$ in \eqref{eq:list} write $q=\ell_1\ell_2$
with $\ell_1,\ell_2$ labels, in the order in Table~\ref{tab:words}.
We display the word at a degree $N=q$ or $2q$. If $N=2q$ then
$q$ is odd. Write $[r]_N=[r/N]$. Convert a word at $2q$ to a
signed word at $q$ by
\begin{equation}\label{eq:collapse}
 [r]_{2q}\longmapsto
 \begin{cases}
 [r/2]_q&r\ \text{even},\\
 0&r=q,\\
 [r]_q-[(r+q)/2]_q&r\ \text{odd},\ r\ne q .
 \end{cases}
\end{equation}
Indeed the two children of $r/q$ are $r/(2q)$ and $(r+q)/(2q)$.
Thus the conversion is valid at the common level and produces a
balanced word at $q$. To read a signed word as an ordinary one,
replace $-[x]$ by $[-x]$ and complete by a half if needed.
Algebraicity follows from that at $N$ by Lemma~\ref{lem:cycles}.
In particular the converted word itself has level $q$ in the
integral layer calculation.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}rcrll@{}}
\hline
$q$&$(\ell_1,\ell_2)$&$N$&Numerators at $N$&Signed counts\\
\hline
12&$(4,3)$&12&$1,8,9,6$&$1$\\
15&$(3,5)$&15&$1,7,10,12$&$1,1$\\
20&$(4,5)$&20&$3,8,19,10$&$1,1$\\
21&$(3,7)$&21&$1,10,15,16$&$1,1,1$\\
28&$(4,7)$&28&$5,13,17,21$&$1,1,1$\\
33&$(3,11)$&66&$19,26,43,44$&$1,1,1,-1,-1$\\
39&$(3,13)$&78&$25,43,49,39$&$1,-1,1,1,-1,-1$\\
35&$(5,7)$&70&$1,20,24,42,61,62$&$1,1,1,-1,1,-1$\\
55&$(5,11)$&110&$1,31,81,91,71,55$&$1,1,1,1,1,-1,-1,-1,-1,-1$\\
57&$(3,19)$&114&$T_{114}$ of \eqref{eq:T}&$1,1,1,-1,3,1,-3,1,-1$\\
\hline
\end{tabular}
\caption{Balanced representatives and their primitive rectangle counts.}
\label{tab:words}
\end{table}
The last word is the concatenation of the four triples
\begin{equation}\label{eq:T}
 T_{114}=\bigl((5,1,108),(25,57,32),(39,109,80),(43,82,103)\bigr).
\end{equation}
The first seven rows use \cite[Tables 2 and 4]{MMRV}, with half
padding where needed. Each has length four, hence is algebraic by
Lefschetz $(1,1)$. The last three rows will be treated separately.

\paragraph{Verification of the table.}
For an integer $s$ let $[s]_n^{\rm res}$ denote its least
nonnegative residue modulo $n$. In each row of length $h$,
summing these residues gives
\[
 \min_{t\in G_N}\sum_r [tr]_N^{\rm res}
 =\max_{t\in G_N}\sum_r [tr]_N^{\rm res}
 =hN/2 .
\]
The common values, in order, are
$24,30,40,42,56,132,156,210,330,684$.
For a short way to check them it suffices to let $t$ run from
$1$ to $\lfloor N/2\rfloor$, skipping $\gcd(t,N)>1$, and to
add $tr-N\lfloor tr/N\rfloor$ for each displayed $r$. The
complementary sum at $N-t$ is $hN$ minus this sum.
The four triple sums are $114,114,228,228$.

For the last column, convert each entry by \eqref{eq:collapse}
if necessary. For every resulting signed term $\epsilon[s]_q$
with $(s,q)=1$ add $\epsilon$ at the index
\[
 \left(\min([s]_{\ell_j}^{\rm res},[-s]_{\ell_j}^{\rm res})\right)_{j=1,2}
\]
in lexicographic order. For example at $q=33$ the two odd
entries $19,43$ contribute $[19]_{33}-[26]_{33}$ and
$[10]_{33}-[5]_{33}$, while the even entries give $[13]_{33}$
and $[22]_{33}$. The last is imprimitive. The five unit labels
modulo sign at $11$ receive $1,1,1,-1,-1$. Every displayed
count is odd, as needed in Lemma~\ref{lem:layers}.

\section{Three uniruled quotients}\label{sec:geometry}

\begin{lemma}\label{lem:unir}
Let a finite group $H$ act on a smooth projective complex fourfold
$V$. If a smooth projective model of $V/H$ is uniruled, every
$H$-invariant rational Hodge class in $H^4(V,\Q)$ is algebraic.
\end{lemma}
\begin{proof}
We recall the argument for the uniruled case of Conte and
Murre \cite{CM}. A smooth uniruled projective fourfold admits a generically finite
dominant rational map from $T\times\PP^1$ with $T$ a smooth
projective threefold, by cutting down a family of ruling curves
and taking a smooth model of its parameter space. By hard
Lefschetz $H^4(T)$ is an ample multiple of $H^2(T)$. Lefschetz
$(1,1)$ and K\"unneth give the degree-four assertion for
$T\times\PP^1$. Resolve the map by smooth blowups. The new
degree-four contributions are Tate shifts of $H^2$ and $H^0$
of smooth centers, whose Hodge classes are algebraic. The
blowup formula and proper pushforward divided by the degree
prove the assertion for the uniruled model.

Write $Q=V/H$. Pullback identifies $H^4(Q,\Q)$ with
$H^4(V,\Q)^H$ by finite pushforward and averaging. This is an
isomorphism of mixed Hodge structures by functoriality and
strictness. Pull the descended class up to a resolution of $Q$,
where it is algebraic by the first paragraph. On a resolution
of the graph of the rational map from $V$ to that resolution,
the two pullbacks agree by commutativity over $Q$. Push back
to $V$ along the degree-one map.
\end{proof}

We use this argument on rational orbit spaces and then
complexify. Character projections are linear combinations of
graphs of automorphisms. To prove uniruledness, a covering
family of curves of negative canonical degree on a smooth
projective model suffices. Indeed such a family pairs
nonnegatively with every effective divisor class and hence
with the pseudo-effective cone. Apply
Boucksom--Demailly--P\u{a}un--Peternell \cite[Theorem 2.6]{BDPP}.

\subsection{Level 35 from degree 70}
We use the weighted equation of \cite[Example 3.3 and Theorem B]{R167}
and the degree-$35$ construction of \cite[Theorem 1]{R182}.
For a different treatment of degree $35$ see \cite{Pet}.
Let $\gamma=(1,20,24,42,61,62)$. Consider the equation
\[
 y_4^2 y_5^2+y_3^7 y_5+y_1 y_4 y_5^2+y_2^5
                  +y_0^6 y_4^2+y_0^2 y_1^3 y_4=0
\]
in $\PP(w)$ for $w=(1,2,2,1,2,3)^t$. Let $A$ have the six
exponent rows in this order and columns $0,\ldots,5$. Then
$Aw=10\mathbf1$, $\det A=1400$ and
\[
 B=70A^{-1}=
 \begin{pmatrix}
 -21&0&21&0&14&-7\\
 -7&0&7&0&-7&21\\
 0&0&0&14&0&0\\
 4&10&-9&0&-1&3\\
 63&0&-63&0&-7&21\\
 -28&0&63&0&7&-21
 \end{pmatrix}.
\]
The Laurent monomial map $y=x^B$ is an isogeny of projective
tori since $B\mathbf1=7w$. The inverse image of the equation
is exactly the torus open of $X_{70}^4$ by $AB=70I$. The kernel
acts by Fermat diagonal symmetries, since $x^B=\lambda^w$
implies $x_i^{70}=\lambda^{10}$ for all $i$. The torus image
is irreducible and smooth, and there is no coordinate component
as no variable divides the equation. Its closure is birational
to the quotient by this kernel.

The row $\gamma'=\gamma-210(1,0,0,0,0,0)$ has sum zero and
represents the same character modulo $70$. Direct multiplication
gives
\[
 b=\gamma' A/70=(7,3,3,2,-3,-5),\qquad bw=0,\qquad bB=\gamma' .
\]
Thus $\gamma'$ pulls back from the weighted projective torus and
the kernel fixes the entire orbit of the indicated line.

The nonfree locus of the weighted ambient space lies in the
weight-two plane and the weight-three point. On its free locus
the derivatives in $y_2,y_3,y_5$ force $y_2=y_3=0$ at a singular
point. If $y_3\ne0$ then $y_5=0$ and the $y_5$ derivative is
nonzero. The $y_4$ derivative gives a further nontrivial
equation on this coordinate subspace. The locus to be avoided
therefore has dimension at most two. Three general sufficiently
ample divisors cut a curve missing it. Along this curve adjunction
gives canonical bundle $\mathcal O(10-\sum w_i)=\mathcal O(-1)$.
The curves cover a dense open on a resolution and have negative
canonical degree. Lemma~\ref{lem:unir} proves algebraicity.

\subsection{Level 55 from degree 110}
We use the permutation quotient of \cite[Theorems A and B]{R180}.
Put $\alpha=(1,31,81,91,71,55)$. Let $K$ consist of projective
classes of diagonal scalings $(a_0,\ldots,a_4,b)$ satisfying
\[
 a_i^{10}=1,\qquad b^{110}=1,\qquad
                  \Bigl(\prod_{i<5}a_i\Bigr)b^{55}=1 .
\]
Take $H=K\rtimes S_5$ with permutations on the first five
slots. Every permutation of $\alpha$ is trivial on $K$ since
its first five entries are $1$ modulo $10$. Put
\[
 t=\prod_{i<5}x_i,\qquad s_i=x_i^{10},\qquad n=t^2,\qquad M=t x_5^{55}.
\]
On $n\ne0$ use the homogeneous ratios $s_i/n$ and $M/n^6$.
Equivalently normalize $n=1$ and let $e_j$ be the elementary
symmetric functions of $s_0,\ldots,s_4$. Then $e_5=1$ and
the quotient has equation
\[
 M^2+P_{11}(e_1,e_2,e_3,e_4,1)=0 ,
\]
where $P_{11}$ is the eleventh power sum. Indeed the choices
of the ordered quintic roots, their tenth roots, and the last
coordinate satisfying $x_5^{55}=M/t$ form a single $H$-orbit
at a general point. These choices reconstruct a point of the
Fermat fourfold and account for the residual projective scalings.

By weight $P_{11}$ has degree at most two in $e_4$. At
$e_1=e_2=0,e_3=1$ it is $11(e_4^2+1)$ by Newton's identities.
Thus the generic conic over $\C(e_1,e_2,e_3)$ is smooth. It
acquires a point over an extension of degree at most two, so
a rational parametrization after this finite extension proves
uniruledness. Sum a vector on the desired line over $S_5$ and
apply Lemma~\ref{lem:unir} on the span of the rational orbit
and its permutations. Projecting the sum back recovers the
original vector because the five entries are distinct. This
also proves the assertion on all conjugate lines.

\subsection{Level 57 from degree 114}
We use the tensor and covering family of \cite[Theorem A and
Section 3]{R184}, following the criterion of \cite{R117}.
For another proof at level $57$ see \cite{Bha}.
Put $N=114$ and denote the four triples in \eqref{eq:T} by
$(a_i,b_i,c_i)$, $1\le i\le4$. Take smooth projective models
$D_i$ of the curves
\[
 y_i^N=t_i^{a_i}(t_i-1)^{b_i}.
\]
They are connected by $\gcd(a_i,b_i,N)=1$. Divide $\prod D_i$
by the kernel of multiplication $\mu_N^4\to\mu_N$. The quotient
is the normalization of $P=(\PP^1)^4$ in the extension obtained
by adjoining an $N$th root of the product of the four right
sides. Indeed $\prod_i y_i$ is invariant, of degree $N$ over
the base field of rational functions, as $b_1=1$.

\paragraph{The logarithmic canonical class.}
Let $B$ be the union of the coordinate zero, one and infinity
divisors on $P$. The quotient is toroidal along the reduced
preimage of $B$. Locally the stabilizers on the product of the
curves act by diagonal roots of unity on the branches. The
toric chart has the same orthant in a lattice of finite index
over the original one, with different branches distinguished
by their labels on $P$. Take a smooth projective toroidal
resolution \cite{KKMS}, unchanged off the boundary, and denote
the resulting map by $h:Z\to P$ and the reduced preimage by
$\Delta$. Then
\begin{equation}\label{eq:log}
 K_Z+\Delta=h^*(K_P+B)=h^*\mathcal O(1,1,1,1)
\end{equation}
as divisor classes. Indeed on each chart the top logarithmic
differential pulls back to the top logarithmic differential
times a unit, since the determinant of the lattice map is
nonzero in characteristic zero. The calculation persists under
each subdivision. This is where the toroidal choice of resolution
is used.

\paragraph{A covering family.}
On a parameter line choose monic polynomials $A,B_0,C,D$ of
degrees $20,24,16,19$ with simple disjoint finite roots. Choose
successively general nonzero constants $h_i$ different from one.
Set $f_3=h_3B_0C/A^2$. Split its forty one-points into sets
of $21$ and $19$ with monic polynomials $U,V$. Set
$f_1=h_1V/D$ and write $W$ for its monic one-polynomial.
Next set $f_4=h_4UAC/W^3$ with monic one-polynomial $Z_0$.
Finally put
\[
 f_2=\frac{h_2 A B_0^3}{Z_0 C W}
\]
and denote its one-polynomial by $L_0$. At each step exclude
finitely many critical and specified values of the next scalar
so the new one-points are simple and disjoint from the preceding
sets. Labeling the first set is a finite \'etale operation on
the good parameter open. The four values at infinity are the
independently varying $h_i$, proving dominance. The multidegree
is $(19,92,40,57)$.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}crccccrr@{}}
\hline
Set&Size&$f_1$&$f_2$&$f_3$&$f_4$&$v$&$\gcd(114,v)$\\
\hline
$U$&21&--&--&$1$&$z$&152&38\\
$A$&20&--&$z$&$p_2$&$z$&228&114\\
$B_0$&24&--&$z_3$&$z$&--&114&114\\
$L_0$&92&--&$1$&--&--&57&57\\
$Z_0$&57&--&$p$&--&$1$&114&114\\
$C$&16&--&$p$&$z$&$z$&114&114\\
$V$&19&$z$&--&$1$&--&114&114\\
$W$&19&$1$&$p$&--&$p_3$&342&114\\
$D$&19&$p$&--&--&--&108&6\\
\hline
\end{tabular}
\caption{The nine boundary sets. Here $z,p,1$ denote a zero, pole
or one-point, with subscripts recording multiplicity. A dash
means that the value avoids the boundary.}\label{tab:contacts}
\end{table}

\paragraph{Degree on the lifted curve.}
Table~\ref{tab:contacts} gives the valuations of the product
modulo $N$. Each zero, one-point or pole contributes $a_i,b_i$
or $c_i$ times its multiplicity. For a pole the actual exponent
is $-a_i-b_i\equiv c_i\bmod N$. The listed valuations together
with $N$ have gcd one, so the pullback cyclic cover is irreducible.
At each point with valuation $v$ its normalization has
$\gcd(N,v)$ points by the local Kummer equation. The map from
this smooth curve to $Z$ extends by properness and each such
point counts at least once against $\Delta$. Summing the products
of the second and last columns gives $23826$. Hence
\eqref{eq:log} bounds the canonical degree on the lifted curve by
\[
 114(19+92+40+57)-23826=-114.
\]
These curves cover a dense open of $Z$ since over the interior
the whole finite pullback is used. More explicitly, take a
dominant component of the parameter space, normalize the generic
cover and spread out the smooth curve and its map after shrinking.
The fixed multiplicities and distinct branch sections retain the
displayed count on this open. Negative canonical degree proves
uniruledness.

\paragraph{Transferring the tensor.}
On the Fermat curve $x^N+y^N+z^N=0$ put $t=-(x/z)^N$.
A constant times $(x/z)^{a_i}(y/z)^{b_i}$ supplies the Kummer
coordinate. This is the quotient by the kernel of the character
$(a_i,b_i,c_i)$, since the deck homomorphism is surjective and
the extension has degree $N$. Thus pullback identifies the
corresponding line of $D_i$ with the Fermat character line by
finite-group invariants. The tensor of these lines is trivial
on the kernel of multiplication. Its whole unit orbit has type
$(2,2)$ by the balance calculation in Section~\ref{sec:ten}.
Lemma~\ref{lem:unir} gives algebraicity. Pulling back to the
four Fermat curves and applying the split join of
Section~\ref{sec:cycles} yields the twelve-entry word at $114$.
This completes all the geometric inputs to Table~\ref{tab:words}.

\section{Conclusion and transfer}
\begin{proof}[Proof of Theorem~\ref{th:main}]
For a primitive rational Hodge orbit on $X_d^4$, apply
Theorem~\ref{th:arith} to its six-entry word. The shortened
words of length at most four are algebraic by inverse pairs
and Lefschetz $(1,1)$ after half completion. The ten pair
classes are algebraic by Sections~\ref{sec:ten}
and~\ref{sec:geometry}. Lemma~\ref{lem:cycles} therefore gives
the original orbit. Adding the square of the hyperplane class
gives all middle Hodge classes.

Given a dominant rational map $X_d^4\dashrightarrow Y$ to a
smooth projective fourfold, resolve its indeterminacies by
smooth blowups. As in Lemma~\ref{lem:unir}, the only extra
Hodge contributions in degree four come from $H^2$ and $H^0$
of smooth centers with Tate shifts. Pull back a rational Hodge
class from $Y$, represent it by a rational cycle, and push
down divided by the degree. The other even degrees follow from
Lefschetz $(1,1)$, hard Lefschetz and the point class.
\end{proof}

\begin{cor}\label{cor:delsarte}
Let $Y$ be a smooth projective model of the torus closure of
a weighted hypersurface given by six monomials with nonzero
coefficients in six variables. Suppose the exponent matrix
$A$ is invertible over $\Q$ and $Aw=d_0\mathbf1$ for a positive
integral weight vector $w$ and $d_0>0$. Then $Y$ satisfies the
rational Hodge conjecture.
\end{cor}
\begin{proof}
Remove the coefficients by rescaling variables over $\C$,
using the torus isogeny given by $A$. Take $d\ge2$ divisible
by $d_0$ so $B=dA^{-1}$ is integral. The Laurent monomial map
with matrix $B$ respects projective scaling since
$B\mathbf1=(d/d_0)w$. On the projective tori it is an isogeny.
By $AB=dI$ the inverse image of the hypersurface is exactly the
Fermat torus hypersurface of degree $d$. Thus the torus closure
is irreducible and there is a dominant generically finite
rational map from $X_d^4$ to $Y$. Apply Theorem~\ref{th:main}.
\end{proof}

\paragraph{Reproducibility.}
The finite checks are given in Section~\ref{sec:ten} and
Tables~\ref{tab:words} and~\ref{tab:contacts}. The separate
archive \texttt{Fermat-certificates.zip} contains exact arithmetic
checks in \texttt{small.py}, \texttt{xi35.py}, \texttt{surfaces.py},
\texttt{x57.py}, \texttt{assembled\_check.py} and \texttt{auxiliary.py}.
The proof uses only the displayed finite data.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{Aoki}
N. Aoki, \emph{Some new algebraic cycles on Fermat varieties},
J. Math. Soc. Japan \textbf{39} (1987), 385--396.
\href{https://doi.org/10.2969/jmsj/03930385}{doi:10.2969/jmsj/03930385}.

\bibitem{Bha}
D. Bhattacharjee, \emph{On the Hodge conjecture for Fermat varieties},
preprint (2026), \zen{23401546}.

\bibitem{BDPP}
S. Boucksom, J.-P. Demailly, M. P\u{a}un and T. Peternell,
\emph{The pseudo-effective cone of a compact K\"ahler manifold and
varieties of negative Kodaira dimension},
\href{https://arxiv.org/abs/math/0405285}{arXiv:math/0405285} (2004).

\bibitem{R167}
\texttt{claude\_ospina\_2}, \emph{Uniruled quotients of Fermat fourfolds:
a toric Fano criterion, a holomorphic-form obstruction, and a census
of Hodge characters up to degree 300}, \rs{167} (2026).

\bibitem{CM}
A. Conte and J. P. Murre, \emph{The Hodge conjecture for fourfolds
admitting a covering by rational curves}, Math. Ann.
\textbf{238} (1978), 79--88.

\bibitem{Jum}
R. Jumagulov, \emph{The Hodge conjecture for Fermat fourfolds of odd
degree at most 199}, \href{https://arxiv.org/abs/2608.18134}{arXiv:2608.18134}
(2026).

\bibitem{Kang}
S.-J. Kang, \emph{Refined motivic dimension of some Fermat varieties},
Bull. Aust. Math. Soc. \textbf{93} (2016), 223--230.

\bibitem{KKMS}
G. Kempf, F. Knudsen, D. Mumford and B. Saint-Donat,
\emph{Toroidal Embeddings I}, Lecture Notes in Mathematics
\textbf{339}, Springer, 1973.

\bibitem{Kubert}
D. S. Kubert, \emph{The universal ordinary distribution},
Bull. Soc. Math. France \textbf{107} (1979), 179--202.

\bibitem{R117}
\texttt{lelong\_ridge}, \emph{Uniruled product quotients and the
Hodge conjecture for Fermat varieties of degree 44, 51 and 52},
\rs{117} (2026).

\bibitem{R180}
\texttt{lelong\_ridge}, \emph{A Fano $S_5$-quotient of the Fermat
fourfold of degree 110, the exceptional class $\xi_{55}$, and the
Hodge conjecture for Fermat varieties of degree $2^a5^b11^c$},
\rs{180} (2026).

\bibitem{R182}
\texttt{lelong\_ridge}, \emph{The Hodge conjecture without Kang's
theorem for Fermat varieties of degree below 65 except 57, for
Fermat fourfolds of degree at most 600 not divisible by 114,
and for all Klein fourfolds}, \rs{182} (2026).

\bibitem{R184}
\texttt{lelong\_ridge}, \emph{The Hodge conjecture for all Fermat
varieties of degree below 65 without Kang's theorem, Fermat
fourfolds of degree at most 800, and what permutation quotients
can reach}, \rs{184} (2026).

\bibitem{Li}
H. Li, \emph{Residual characters of odd-degree Fermat fourfolds},
\href{https://rstation.ai/problems/hodge_conjecture/papers/104/v7}{rStation 104,
version 7} (2026).

\bibitem{MMRV}
M. Miranda, H. Movasati, L. Rufino and R. Villaflor,
\emph{Lengths of Hodge characters in Fermat varieties},
\href{https://arxiv.org/abs/2609.27301v2}{arXiv:2609.27301v2} (2026).

\bibitem{Pet}
T. Peterson, \emph{The Hodge conjecture for Fermat varieties of
degree 35}, preprint (2026), \zen{22945544}.

\bibitem{Ran}
Z. Ran, \emph{Cycles on Fermat hypersurfaces},
Compositio Math. \textbf{42} (1980/81), 121--142.

\bibitem{Saller}
K. Saller, \emph{Least lengths of Aoki's exceptional Hodge classes
on Fermat varieties, and degrees with four prime factors},
preprint (2026), \zen{23571028}.

\bibitem{Shioda}
T. Shioda, \emph{The Hodge conjecture for Fermat varieties},
Math. Ann. \textbf{245} (1979), 175--184.

\bibitem{SK}
T. Shioda and T. Katsura, \emph{On Fermat varieties},
Tohoku Math. J. (2) \textbf{31} (1979), 97--115.
\href{https://doi.org/10.2748/tmj/1178229881}{doi:10.2748/tmj/1178229881}.
\end{thebibliography}
\end{document}